\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Linear independence of Lambert sums over power classes},
 pdfsubject={Signed Lambert series and approximate invariance under prime powers}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\pr}{\mathcal P}
\begin{document}
\begin{center}
{\fontsize{16}{20}\selectfont\bfseries Linear independence of Lambert sums over power classes\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}
\begin{abstract}
Color the squarefree positive integers in any way and give \(uk^2\)
the color of \(u\) when \(u\) is squarefree. For each color in use,
sum \(1/(b^n-1)\) over the integers of that color. We prove that these
sums, together with \(1\), are linearly independent over \(\Q\) for
every integer \(b\ge2\). We extend this result to
\(r\)-th powers for every integer \(r\ge1\), allowing changes to each
original color set at \(X^{o(1)}\) positions through \(X\).
For a nonempty union of whole classes we prove independence at
the positive powers of \(b\) and determine when it persists upon
including the powers of \(-b\). We also show how sparse changes
can break every relation. If powers of two are deleted from the
positive integers, the sums for the remaining set at all distinct
powers of both bases, together with \(1\), are independent exactly
when infinitely many powers of two are deleted and infinitely many
are retained.
Finally, suppose a bounded integer sequence \(a\) of infinite support
gives a rational Lambert sum. We prove that, outside an arbitrarily
small proportion of the primes \(p\in[Z,2Z]\), the equality
\(a(p^r n)=a(n)\) fails at least \(Z^\delta\) times through
\(n\le Z^C\) for suitable \(C,\delta>0\) and all large \(Z\).
A longer search reduces the exceptional set to \(O(Z^{1-c})\)
for some \(c>0\).
\end{abstract}

\section{Coloring the exponents}\label{sec:intro}

Color \(2\) red and \(3\) blue. Color every other squarefree positive
integer red or blue as you please. Extend the coloring by giving
\(uk^2\) the color of its squarefree part \(u\). The two rows below show
some of the forced colors. Sum over \emph{all} exponents of each color.
\[
 \begin{array}{c|rrrrr}
 \text{red}&2&8&18&32&50\\
 \text{blue}&3&12&27&48&75
 \end{array}
 \qquad
 R=\sum_{n\ {\rm red}}\frac1{2^n-1},\qquad
 B=\sum_{n\ {\rm blue}}\frac1{2^n-1}.
\]
Could \(R-B\) be rational? The choices at the other squarefree
integers let us arrange cancellation in many ways. Knowing that \(R\), \(B\) and \(R+B\) are irrational would leave
the question open. We prove that \(1,R,B\) are linearly independent
over \(\Q\) for \emph{every} such coloring.
Independence survives even if we recolor the powers of two
afterwards (Corollary~\ref{cor:edits}).

Throughout, \(b\ge2\) and \(r\ge1\) are integers and \(\N=\{1,2,\ldots\}\).
For a bounded sequence \(a\) or a set \(A\), write
\[
       L_b(a)=\sum_{n\ge1}\frac{a(n)}{b^n-1},\qquad
       L_b(A)=L_b(\ind_A)\quad(A\subseteq\N).
\]
An \(r\)-th power class consists of all \(uk^r\), \(k\ge1\), for one
\(u\) divisible by no \(r\)-th power of a prime. Unique factorization
partitions \(\N\) into these classes. For squares, \(12=3\cdot 2^2\)
and \(18=2\cdot 3^2\) belong to different classes despite having the
same prime divisors.

\begin{theorem}\label{th:colors}
If the sets \(A_i\) are nonempty, pairwise disjoint unions of
\(r\)-th power classes, then \(1\) and all the \(L_b(A_i)\) are
linearly independent over \(\Q\). One may leave any classes unused.
\end{theorem}

For overlapping unions, a finite rational combination of the sums is
rational exactly when the corresponding combination of the indicators
vanishes on every class. Indeed, partition the classes by their
membership in the finitely many unions. We will prove both assertions
using the following signed result.

\begin{theorem}\label{th:exact}
Let \(a\) be a bounded integer sequence, nonzero somewhere. Suppose
that outside a finite set of primes, every prime \(p\) satisfies
\begin{equation}\label{eq:period}
                     a(p^r n)=a(n)\qquad(n\ge1).
\end{equation}
Then \(L_b(a)\) is irrational.
\end{theorem}

To deduce Theorem~\ref{th:colors}, clear denominators in a proposed
relation. Each indicator satisfies~\eqref{eq:period} at every prime.
Disjointness makes the resulting sequence nonzero as soon as any sum
has nonzero coefficient.

\subsection{How many failures of the identity?}

For signs of either kind some restriction is essential. The M\"obius
function gives
\[
              L_b(\mu)=\sum_{n\ge1} b^{-n}\sum_{d\mid n}\mu(d)=1/b .
\]
Our quantitative result describes a feature that \emph{every} rational
example with infinite support must share. Put
\[
 E_a(p;Y)=\#\{n\le Y:a(p^r n)\ne a(n)\}.
\]
The cutoff applies to \(n\), so the larger argument can reach \(p^rY\).
All logarithms are natural unless a base is indicated.

\begin{theorem}\label{th:quant}
Let \(a\) be a bounded integer sequence of infinite support with
\(L_b(a)\in\Q\). In both bounds below \(p\) runs through primes in
\([Z,2Z]\), and the bound holds for every sufficiently large \(Z\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=5pt]
\item For every \(\eps>0\) there are \(C<\infty\) and \(\delta>0\)
such that
\begin{equation}\label{eq:poly}
        \#\{p:E_a(p;Z^C)\le Z^\delta\}<\eps Z/\log Z .
\end{equation}
\item With \(c=1/(10^7rb)\),
\begin{equation}\label{eq:few}
        \#\{p:E_a(p;\exp((\log Z)^{126}))\le Z^c\}< Z^{1-c}.
\end{equation}
\end{enumerate}
\end{theorem}

In (i) the search stops at a fixed power of the prime scale. We can
make the exceptional proportion arbitrarily small by adjusting that
power and the exponent \(\delta\). In (ii) a longer search gives a
power saving in the number of exceptions. In particular the primes
satisfying~\eqref{eq:period} have convergent reciprocal sum, by
summing \(2^{-kc}\) over the intervals starting at \(Z=2^k\).
Section~\ref{sec:apps} gives examples that use the two bounds in
different ways.

\subsection{Earlier results and the two proofs}

Erd\H{o}s asked whether \(L_2(A)\) is irrational for every infinite
\(A\subseteq\N\) \cite[p.~62, (iii)]{EG}, \cite{Bloom}. A single
square class has finite reciprocal sum. For finitely many such classes
the signed conclusion already follows from our earlier sparse theorem
\cite[Theorem~1]{Sparse}. Arbitrary unions can have positive density.
Luca and Tachiya
\cite[Theorem~1.1]{LT}, \cite[Theorem~A]{LTR} treat nonzero periodic
integer coefficients, including signs. Theorem~\ref{th:exact}
recovers their conclusion for positive bases. For a period \(h\)
take \(r=\varphi(h)\) and use Euler's theorem at \(p\nmid h\).
Our colorings can be aperiodic.

For \emph{nonnegative} coefficients our earlier variation theorem
\cite[Theorem~1(ii)]{Variation} gives a stronger bound in a polynomial
range. At each sufficiently large scale only a bounded number of
primes are exceptional. This treats each color separately. Theorem~\ref{th:quant} allows cancellation
between colors. Our reciprocal mass bound \cite[Theorem~1]{Mass} applies to signs
but gives no obstruction when the support is all of \(\N\).
For the opening difference even the absolute value of every
coefficient is fixed.

Section~\ref{sec:short} gives a self-contained proof of
Theorem~\ref{th:exact} using elementary prime estimates. It explains
how to keep one divisor sum nonzero through all possible choices of
signs. Section~\ref{sec:apps} applies Theorems~\ref{th:exact}
and~\ref{th:quant} to powers of the base. In particular, sparse changes can destroy a relation involving
both signs, but cannot create one between previously independent
sums (Corollary~\ref{cor:deletions}).

For the quantitative theorem two difficulties arise. We may have to
build an integer using primes from a restricted list, and even those
primes may fail~\eqref{eq:period} on different inputs. We compare two
integers chosen to make the errors agree, while the divisor sums we
want to detect remain different. Sections~\ref{sec:reading}--\ref{sec:choice}
explain the comparison. The estimates for choosing the integers use
Dirichlet characters, the multiplicative large sieve and Jacobi sums.

\section{One surviving divisor sum}\label{sec:short}

For any bounded integer sequence \(a\) put \(F_a(y)=\sum_{d\mid y}a(d)\).
Expanding each summand in a geometric series gives
\[
          L_b(a)=\sum_{y\ge1} b^{-y}F_a(y).
\]
Absolute convergence follows by comparison with the same expansion
for the constant sequence \(\|a\|_\infty\). If \(L_b(a)\in\Q\), remove
from its denominator all prime factors dividing \(b\), leaving \(q\).
Then \((q,b)=1\), and for every sufficiently large integer \(w\)
\begin{equation}\label{eq:read}
               q\sum_{i\ge1} b^{-i} F_a(w+i)\in\Z .
\end{equation}
Indeed, multiply by \(qb^w\) and subtract the first \(w\) terms.
We call the integer in~\eqref{eq:read} the \emph{reading} at \(w\).
Following Erd\H{o}s \cite[pp.~63--64]{E48}, we will make a long stretch
of terms in~\eqref{eq:read} integral and bound the rest. We need one
exceptional term that we can recognize even when the signs are unknown.

\subsection{One more choice of exponent}

For squares in base two, fix every exponent of a divisor except that
of a prime \(p\) satisfying~\eqref{eq:period}. As the remaining exponent
increases, the coefficients repeat in pairs
\[
                         A,\ B,\ A,\ B,\ A,\ B,\ldots .
\]
If \(p^3\) exactly divides the argument, the four choices contribute
an even sum. If \(p^4\) exactly divides it, the five choices contribute
\(A\) modulo two. This extra copy lets us preserve a known value at
one argument while making the terms at its neighbors integral.

\begin{proof}[Proof of Theorem~\ref{th:exact}]
Fix a prime \(\ell\mid b\). Divide \(a\) by the largest power of
\(\ell\) dividing all its entries, and take the first \(t\) with
\(\ell\nmid a(t)\). Then \(\ell\nmid F_a(t)\). Suppose the sum is
rational and take \(q\) from~\eqref{eq:read} for the normalized sequence.
Let \(D=r\ell\) in this section. Choose \(u\) coprime to \(t\) and
to all exceptional primes in Theorem~\ref{th:exact}. At each \(p^k\)
exactly dividing \(u\), the \(Dk+1\) choices of exponent in a divisor
of \(n=tu^D\) give \(\ell k\) periods and one extra copy. Consequently
\[
             F_a(n)\equiv F_a(t)\pmod\ell,\qquad
             \dist(qF_a(n)/b,\Z)\ge1/b .
\]
For \(2\le i\le J\) we want \(i\) fresh primes satisfying
\eqref{eq:period}, each to exact exponent \(rb-1\) in \(n+i-1\).
Each coordinate then gives \(b\) copies of a whole period. Grouping
the divisors in all \(i\) coordinates gives \(b^i\mid F_a(n+i-1)\).

\subsection*{Primes at the neighboring positions}
We show that for each \(1\le h<J\) we have more than \(J^3\) choices
of prime \(p>J^5\), of size \(J^{O_{t,D}(1)}\), with a simple nonzero
root of \(tU^D+h\) modulo \(p\). The size bound will keep the final
tail short. Put \(Y=J^{12}\) and
\[
                         G(y)=1+tD^D h^{D-1}y^D .
\]
Since \(t(Dhy)^D+h=hG(y)\), every prime dividing \(G(y)\)
avoids \(tDh\) and gives the required root \(U=Dhy\). The log of \(\prod_{y=1}^Y G(y)\) is at least
\(D\log(Y!)=(12D-o(1))Y\log J\). There are at most \(D\) roots of
\(G\) modulo each prime power, by simple lifting. Summing over those
powers, a prime contributes at most
\[
                DY\frac{\log p}{p-1}+O_{t,D}(\log J).
\]
By Mertens' estimate \cite[Theorem~2.15]{Petrow} the primes up to
\(J^5\) account for at most \((5D+o(1))Y\log J\). Each larger prime
contributes \(O_{t,D}(Y J^{-5}\log J)\), proving the claim.

Choose the primes successively. For large \(J\) all avoid \(t\) and the
fixed exceptions. Lift the root to \(p^{rb-1}\) and choose any lift
other than the root modulo \(p^{rb}\). Also take \(u\equiv1\) modulo
the primes of \(t\) and the exceptional primes. The Chinese remainder
theorem gives one unit class modulo a product \(Q\) with
\(\log Q\asymp J^2\log J\), with the fixed data understood.

\subsection*{Bounding the tail}
Choose \(u\) uniformly in this class in \((Q^2,2Q^2]\).
Write \(\omega(y)\) for the number of distinct prime factors of \(y\)
and \(\tau(y)\) for its number of divisors. With probability tending
to one,
\[
                    \omega(n+i-1)\le\sqrt J
                    \qquad(J<i\le J^4).
\]
Indeed, none of the primes just used for neighbors divides any of
these integers, since the shifts differ by less than \(J^5\).
The other primes dividing \(Q\) form a fixed set. If a bound fails,
take the \(k=\lfloor\sqrt J/(20D)\rfloor\) smallest prime factors
outside \(Q\), without repetition. There are at least \(\sqrt J/2\)
available. By the geometric mean bound, their product \(s\) is at
most \((Q^{3D})^{2k/\sqrt J}\le Q^{1/2}\). Each of at most \(D^k\)
classes modulo \(s\) has probability at most \(2/s\). The probability
of any failure is therefore at most
\[
           \frac{2J^4}{k!}
              \left(D\sum_{p\le Q^{1/2}}\frac1p\right)^k=o(1),
\]
since \(\log\log Q=O(\log J)\).

For a successful \(u\) the divisor counts in this range are at most
\((1+3D\log_2 Q)^{\sqrt J}=b^{o(J)}\), even allowing repeated factors.
Beyond \(J^4\) use \(\tau(n+i-1)\le n+i\) and \(\log n=O(J^2\log J)\).
Thus in~\eqref{eq:read} with \(w=n-1\) the tail after \(J\) tends
to zero. The first term stays at distance at least \(1/b\) from
\(\Z\) and the next \(J-1\) terms are integers. This is impossible.
\end{proof}

\section{Changes of color and powers of the base}\label{sec:apps}

\subsection{Two ways to relax the coloring rule}

\begin{corollary}\label{cor:edits}
Start with the sets in Theorem~\ref{th:colors}. For each \(i\) replace
\(A_i\) by \(B_i\) with
\[
                \#((A_i\triangle B_i)\cap[1,X])\le X^{o(1)}.
\]
Then \(1\) and the \(L_b(B_i)\) remain linearly independent over \(\Q\).
\end{corollary}

\begin{proof}
Take a nontrivial finite integer combination \(a\) of the new
indicators. Before the changes the corresponding combination is
nonzero on a whole class, which has \(\asymp X^{1/r}\) elements
through \(X\). Thus \(a\) has infinite support. For any fixed \(C\),
a failure through \(Z^C\) requires an edit at \(n\) or \(p^rn\).
There are at most \(Z^{o(1)}\) edits through \((2Z)^r Z^C\) for the
sets in the combination. This contradicts~\eqref{eq:poly} with
\(\eps=1/2\) if the sum is rational, by the prime number theorem \cite{PNT}.
\end{proof}

Here \(X^{o(1)}\) as an upper bound means at most \(X^\alpha\)
eventually for every \(\alpha>0\). For example, we may recolor all integers
\(\lfloor\exp((\log k)^2)\rfloor\), \(k\ge2\). This list has
\(\exp((1+o(1))\sqrt{\log X})\) members through \(X\). At the much
larger cutoff in~\eqref{eq:few} the list already has more than \(Z^c\)
members, so a direct count of edits there would be too expensive.

Alternatively, keep the rule only at a thin set of primes.
For each sufficiently large \(k\) choose any
\(\lceil 2^{k(1-c)}\rceil\) primes from \([2^k,2^{k+1}]\), which is
possible by the prime number theorem. Call the union \(P\).
Color the integers that are divisible by no \(p^r\) with \(p\in P\)
arbitrarily, then extend the coloring by removing such powers.
At each \(p\in P\) the rule~\eqref{eq:period} holds exactly. Every
color in use occurs infinitely often. By~\eqref{eq:few} the color
sums and \(1\) are linearly independent, even though
\(\sum_{p\in P}1/p<\infty\). The other primes impose no constraints.
For example, with \(r=1\) the color of \(n\) is determined by what
remains when we strip from \(n\) all its prime factors in \(P\).

\subsection{The same selection at different bases}

Put \(L_j=L_{b^j}(A)\) for a fixed infinite set \(A\), and write
\(a=\ind_A\). The following gives a test for all finite rational
relations among \(1,L_1,L_2,\ldots\).

\begin{corollary}\label{cor:dilate}
Suppose that at least one of the following holds along an unbounded
sequence of scales, with \(r\) fixed in the first two conditions.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item For some \(\eps>0\), at least \(\eps Z/\log Z\) primes in
\([Z,2Z]\) have \(E_a(p;Z^{C(Z)})\le Z^{o(1)}\), where \(C(Z)\to\infty\).
\item At least \(Z^{1-c}\) primes \(p\in[Z,2Z]\) have
\(E_a(p;\exp((\log Z)^{126}))=o(Z^c)\), with \(c\) as in
Theorem~\ref{th:quant}. Both error bounds are uniform over the primes
in question.
\item At most \(X^{o(1)}\) distinct primes divide the members of
\(A\cap[1,X]\).
\end{enumerate}
For finitely supported rational coefficients \(c_j\),
\begin{equation}\label{eq:rel}
 \sum_{j}c_j L_j\in\Q\quad\Longleftrightarrow\quad
 h(n):=\sum_{j\mid n} c_j a(n/j)=0
                        \quad\text{for all sufficiently large }n.
\end{equation}
If infinitely many primes divide members of \(A\), then
\(1,L_1,L_2,\ldots\) are linearly independent over \(\Q\).
\end{corollary}

\begin{proof}
Clear denominators. The combination equals \(L_b(h)\) by grouping
the exponents, so finite support suffices. Suppose \(h\) has infinite
support. For \(p\) larger than every index used,
\[
 h(p^r n)-h(n)=\sum_{j\mid n}c_j\big(a(p^rn/j)-a(n/j)\big).
\]
Thus \(E_h(p;Y)\le|\supp c| E_a(p;Y)\). In (a) or (b) the respective
bound in Theorem~\ref{th:quant} precludes rationality. In (c) only
the fixed prime factors of the indices \(j\) can enlarge the prime
list. Lemma~\ref{lem:support} below rules out this case.

Finally suppose \(c\ne0\) and \(h\) has finite support. Collect all
prime factors of the members of \(\supp c\) and \(\supp h\) in a finite
set \(S\). If some member of \(A\) has part \(v>1\) outside \(S\),
let \(u\) be the least member with this same part, and \(j\) the least
index with \(c_j\ne0\). Then \(h(ju)=c_j\). Every larger index would
require a smaller member of \(A\) with the same part \(v\).
But \(ju\) has a prime factor outside \(S\), a contradiction.
\end{proof}

For a nonempty union of whole power classes this independence already
follows from Theorem~\ref{th:exact}. If \(j\) is the first index with
\(c_j\ne0\) and \(u=\min A\), then \(h(ju)=c_j\). Also
\(h(p^r n)=h(n)\) for all primes \(p\) larger than the indices used.
Thus \(L_b(h)\) is irrational after clearing denominators.
For comparison, \(A=\{1,2,4,8,\ldots\}\) gives \(L_1-L_2=1/(b-1)\).
Our earlier result \cite[Section~2]{Mass} gives the same test
\eqref{eq:rel} if \(\sum_{n\le X,\,n\in A}1/n=o(\log\log X/\log\log\log X)\)
along a sequence of cutoffs. The symmetry conditions here also apply
to sets with positive density.

\subsection{What changes for negative bases?}\label{sec:negative}

We use the same definition of \(L\) for negative bases.
Let \(S\) be the set of positive integers representable as a sum
of two squares. An integer belongs to \(S\) precisely when every
prime congruent to \(3\) modulo \(4\) occurs to even exponent.
Thus \(S\) is an infinite union of whole square classes.

Duverney and Tachiya \cite[Example~1.2]{DT} proved
independence of \(1\) and the sums \(L_{q^j}(S)\), \(j\ge1\),
for each fixed integer \(|q|>1\). Their result also includes higher
powers of the exponents in \(S\).

Can we combine the two choices \(q=b\) and \(q=-b\)? For any set
\(A\) put
\[
 R_b(A)=L_{-b}(A)+L_b(A)-4L_{b^2}(A)+2L_{b^4}(A).
\]
Suppose that for every \(n\), \(n\in A\) if and only if \(2n\in A\).
In \(L_{-b}(A)+L_b(A)\) the even members \(2A\) contribute
\(2L_{b^2}(A)\), and the odd members \(A\setminus 2A\) contribute
\(2L_{b^2}(A)-2L_{b^4}(A)\). Hence \(R_b(A)=0\). This applies to
both \(S\) and \(\N\). The relation uses both \(b\) and \(-b\),
which no single choice of \(q\) includes.

Taking just the first member of each square class gives the
squarefree integers. For those exponents Duverney and Tachiya
\cite[Example~1.1]{DT} proved independence at positive powers of two.
Krisman treated positive powers of even \(b\) \cite[Theorem~C]{Keven}
and the combined family at odd \(b\) \cite[Theorem~1.1]{Kodd}.

Return to a nonempty union \(A\) of whole \(r\)-th power classes.
Only the odd powers of \(-b\) add new bases.

For \(r=2\) let \(O\) and \(E\) be the sets of odd \(t\) for which
\(t\in A\) and \(2t\in A\), respectively. Then
\begin{equation}\label{eq:both}
       1,\quad L_{b^j}(A)\quad(j\ge1),\quad
       L_{-b^j}(A)\quad(j\ge1\text{ odd})
\end{equation}
are linearly independent precisely when \(O\) and \(E\) are both
nonempty and different. For instance the class of \(1\) alone
gives dependence, whereas the union of the classes of \(1\) and
\(6\) gives independence. In the latter example \(O\) consists of
odd squares and \(E\) of three times odd squares.

\begin{corollary}\label{cor:both}
For general \(r\) and each odd \(t\), write
\[
                  P_t(z)=\sum_{i=0}^{r-1}\ind_A(2^i t)z^i .
\]
The family~\eqref{eq:both} is dependent over \(\Q\) exactly in the
following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \(A\) has no odd member.
\item Every nonzero \(P_t\) is the same polynomial \(P\), and
\(P\) divides \(1-z^r\) in \(\Q[z]\).
\end{enumerate}
\end{corollary}

\begin{proof}
Use the ring of complex functions on odd positive integers with
Dirichlet convolution \((f*g)(t)=\sum_{d\mid t}f(d)g(t/d)\).
It has no zero divisors. Indeed at the product of the first nonzero
indices only that pair contributes. Identify scalars with functions
supported at \(1\).

Record the power of two in an index by \(z\), and its odd part by
the argument in this ring. Thus \(\ind_A\) is represented by the
formal series \(F(z)\) whose coefficient at \(z^i\) is the function
\(t\mapsto\ind_A(2^i t)\). Since the coefficients repeat every \(r\)
steps, \(F=\mathcal P(z)/(1-z^r)\), where \(\mathcal P\) has
components \(P_t\). Put \(O=\mathcal P(0)\), now the indicator
of the odd members.

Multiplying an index by \(2^i d\), \(d\) odd, acts by multiplication
by \(z^i\) times the point mass at \(d\). Thus a combination at the
positive powers acts by a polynomial \(C(z)\) with finitely supported
rational coefficients in the ring. For the negative bases only
odd \(j\) occur, so their multiplier \(D\) is constant in \(z\).
At odd exponents the identity
\[
                    \frac1{-x-1}=-\frac1{x-1}+\frac2{x^2-1}
\]
replaces \(O\) by \(-O+2zO\), while even exponents are unchanged.
Thus the grouped coefficients of the combination are represented by
\[
                 H=(C+D)F-2(1-z)D O.
\]
The resulting sequence is bounded and satisfies~\eqref{eq:period}
at every odd prime avoiding the finitely many multipliers.
Indeed multiplication by such a \(p^r\) preserves parity, divisibility
by each multiplier and membership of the quotient in \(A\).
By Theorem~\ref{th:exact}, after clearing denominators the combination
is rational precisely when that sequence vanishes identically. Thus
a dependence is equivalent to
\begin{equation}\label{eq:neg}
           (C(z)+D)\mathcal P(z)=2(1-z)(1-z^r)D O
\end{equation}
with \(C,D\) not both zero.

Here \(C\) records the positive-base coefficients and \(D\) the
negative-base coefficients, so every such choice is allowed.
If \(O=0\) the signs of the bases make no difference. Otherwise
\(D\ne0\) in any relation. Over the fraction field of our ring,
\(\mathcal P(z)/O\) has constant term one and divides
\((1-z)(1-z^r)\). This last polynomial splits already over \(\mathbb C\).
Consequently the normalized divisor is a scalar polynomial \(P(z)\),
a product of factors \(1-\zeta z\) with \(\zeta^r=1\). The identity
\(\mathcal P=O P\) gives \(P_t=P\) when \(t\in A\) and zero otherwise.
In particular \(P\) has zero-one coefficients, so \(P(1)>0\).
It therefore divides \(1-z^r\) over \(\Q\). Conversely in (ii)
\(P(0)=1\), so choose \(D=1\) and
\(C(z)=2(1-z)(1-z^r)/P(z)-1\) in~\eqref{eq:neg}.
For squares the only such \(P\) are \(1\) and \(1+z\), proving
the stated test. In particular for \(A=\{k^2:k\ge1\}\) the choice
\(P=1\) gives
\[
 L_{-b}(A)+L_b(A)-2L_{b^2}(A)-2L_{b^4}(A)+2L_{b^8}(A)=0.
\]
\end{proof}

\subsection{Deleting powers of two}\label{sec:delete}

Start with all positive integers and delete any selection of the
powers of two. The remaining set \(A\) always has density one.
The positive powers of \(b\) always give independent sums together
with \(1\). When we include the negative bases we obtain
\[
 \text{\eqref{eq:both} is independent}
 \quad\Longleftrightarrow\quad
 \begin{gathered}
   \text{infinitely many powers of two are deleted}\\[-1pt]
   \text{and infinitely many are retained.}
 \end{gathered}
\]
For example, deleting \(2^{k^2}\) for all \(k\ge1\) gives
independence. Deleting \(2^k\) for all \(k\ge1\) gives dependence.

Here is the general principle. A number with odd part \(t\) has
the form \(2^i t\), \(i\ge0\). We can change membership along
several such sequences at once.

\begin{corollary}\label{cor:deletions}
Let \(A_0\) be a nonempty union of \(r\)-th power classes and
suppose \(\#((A\triangle A_0)\cap[1,X])\le X^{o(1)}\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item The sums at the positive powers of \(b\), together with \(1\),
remain independent. If the family~\eqref{eq:both} for \(A_0\) is
independent, it remains independent for \(A\).
\item Suppose \(A_0=\{k^r:k\ge1\}\) and the changes involve only
finitely many distinct odd parts. Then the family~\eqref{eq:both} for \(A\)
is independent exactly when
\[
                 \ind_A(2^r n)\ne\ind_A(n)
                     \quad\text{for infinitely many } n.
\]
\end{enumerate}
\end{corollary}

Taking \(r=1\) and odd part \(1\) proves the assertion above,
since a binary sequence changes infinitely often exactly when both
digits recur infinitely often. For \(r=2\), start with the squares
and add any selection of \(6\cdot4^k\), \(k\ge1\). Independence
holds exactly when infinitely many are added and infinitely many
omitted. Thus adding just \(6\cdot4^{k^2}\), \(k\ge1\), breaks all
relations, with only \(O(\sqrt{\log X})\) additions through \(X\).

\begin{proof}
Use the multipliers \(C,D\) from Section~\ref{sec:negative}, clearing
denominators. Write \(H_0,H\) for the grouped coefficients before and
after the changes. We first show that if \(L_b(H)\) is rational, then
\[
                    H\text{ has finite support},\qquad H_0=0.
\]
Indeed, the changes to the grouped coefficients lie in finitely many
fixed dilates of \(A\triangle A_0\). At all sufficiently large primes
\(p\), \(H_0(p^r n)=H_0(n)\). For every fixed \(K\) and
\(Z\le p\le2Z\), counting the changes through \((2Z)^r Z^K\)
therefore gives \(E_H(p;Z^K)\le Z^{o(1)}\) uniformly. If \(H\)
had infinite support this would contradict Theorem~\ref{th:quant}(i)
with \(\eps=1/2\) and the prime number theorem. Any nonzero value
of \(H_0\) at \(n_0\) recurs at \(n_0 u^r\) for every \(u\)
coprime to a fixed product of primes. That gives \(\gg X^{1/r}\)
nonzero terms through \(X\), too many to disappear. Thus every
relation for \(A\) would already hold for \(A_0\) with the same
multipliers \(C,D\), possibly with a different constant term.
This proves (i).

For (ii), a perfect \(r\)-th power has exponent of two divisible
by \(r\). Thus every nonzero \(P_t\) for \(A_0\) is \(1\), and
\(H_0=0\) in~\eqref{eq:neg} gives
\[
                       C+D=2(1-z)(1-z^r)D.
\]
In a nontrivial relation \(D\ne0\). Write \(F_A\) for the series
of the new indicator as in Section~\ref{sec:negative}. Substitution
gives
\[
 H=2D(1-z)\big((1-z^r)F_A-F_A(0)\big)
   =2D(1-z)\sum_{i\ge1} g_i z^i,
\]
where, for odd \(t\),
\[
              g_i(t)=\ind_A(2^i t)-\ind_A(2^{i-r}t),
\]
with the second term zero for \(i<r\). Each \(g_i\) vanishes
outside the fixed finite list of odd parts, since the two terms
agree for the original powers.

If \(H\) has finite support, then \(D(g_i-g_{i-1})=0\) for all
large \(i\). There are no zero divisors, so the functions \(g_i\)
are eventually constant in \(i\). That constant must be zero, since
a nonzero difference at a fixed \(t\) would make the indicator
unbounded by iteration in steps of \(r\). Only finitely many levels
\(i\) can now contain a difference, and at each such level only the
finitely many edited odd parts can contribute. Hence the indicators
in (ii) agree eventually. Conversely, eventual agreement makes
all but finitely many \(g_i\) zero. Take \(D=1\) and
\(C=2(1-z)(1-z^r)-1\). Then \(H\) has finite support, and the
rational number \(L_b(H)\) supplies a relation with \(1\).
\end{proof}

\paragraph{Why the odd parts matter.}
Take \(r=1\) and delete \(3^k\) for every \(k\ge0\) from \(\N\),
leaving \(A\). There are only \(O(\log X)\) deletions through \(X\).
Yet each \(3^k\) is absent and \(2\cdot3^k\) is present. All these
differences occur at level \(1\), with distinct odd parts.

A relation survives. Starting from \(R_b(\N)=0\), deleting an odd
exponent \(n\) adds \(2/(b^{2n}-1)-2/(b^{4n}-1)\) to \(R_b\).
Replacing \(b\) by \(b^3\) sends the contribution at \(3^k\) to
the one at \(3^{k+1}\). Subtraction leaves just the term for \(n=1\),
giving
\[
 R_b(A)-R_{b^3}(A)=\frac{2}{b^2-1}-\frac{2}{b^4-1}.
\]
Since the right side is rational, the family~\eqref{eq:both} is dependent.

\section{A sieve with a relative error}\label{sec:sieve}

We now prove Theorem~\ref{th:quant}. Return to \(b\ge2\) and
suppose the Lambert sum is rational. In Section~\ref{sec:short} we
could rely on \(a(p^r n)=a(n)\) at every input for each prime we
used. Now each available prime can have its own list of failures.
Even a single failure can spoil the count of complete periods in a
divisor sum.

Section~\ref{sec:common} will replace \(a\), over the range we need,
by one sequence \(G\) with exact symmetries at many of the primes.
The price is a short list of inputs \(e\) where \(G(e)\ne a(e)\).
Rationality gives integral readings~\eqref{eq:read} for \(a\) alone.
How can we use the symmetries of \(G\) in those readings?

Consider one changed input, say \(9\). Its contribution to
\(F_a(y)-F_G(y)\) is \(a(9)-G(9)\) whenever \(9\mid y\), and
zero otherwise. Start two readings at integers congruent modulo
\(9\). At every position this contribution is the same in both
readings and disappears on subtraction. Yet the two integers can
have different prime factorizations. We will exploit that freedom
to make the two divisor sums for \(G\) disagree at one chosen
position. For each changed input we need matching divisibility
only in the initial parts of the readings. We will arrange this
by congruences for small inputs and by making larger ones divide
neither argument.

Two estimates make this comparison possible. First, we need enough
nonzero coefficients to find one outside the list of changes.
Second, we must keep the tails of both readings small despite the
congruences. For both tasks we sieve out small prime factors at
nearby positions. In Section~\ref{sec:support} we sieve ordinary
integers on a progression. In Section~\ref{sec:divisors} we sieve
products of primes in a prescribed residue class. The probability
of surviving can be smaller than any fixed negative power of
\(\log Z\), so we need errors small relative to that probability.

\subsection{Inclusion and exclusion in blocks}

At each of finitely many primes \(s\) let a hit mean membership in a
specified set of residues. The local space is either all residues or
the group of units. In the model, choose residues uniformly and
independently at different primes. The actual residues will all come
from one integer. Write \(\theta_s\le1/2\) for the
chance of a hit and \(V=\prod_s(1-\theta_s)\) for the probability of
none. Split the primes into blocks indexed by \(h\ge1\).
Write \(R_h\) for the number of hits in block \(h\),
\(\mu_h=\sum_{s\text{ in }h}\theta_s\) and \(V_h\) for its survival
probability. Take even integers
\(L_h\ge 100(\mu_h+h)\). In a single block put
\[
    U_h=\sum_{e=0}^{L_h}(-1)^e\binom{R_h}{e},\qquad
    W_h=\binom{R_h}{L_h}.
\]
For the indicator \(I\) of no hits, Bonferroni's inequalities give
\begin{equation}\label{eq:bon}
      U-\sum_h W_h\prod_{g\ne h}U_g\ \le I\le\
      U=\prod_h U_h.
\end{equation}
Indeed \(0\le U_h-\ind_{R_h=0}\le W_h\), and we can replace the
factors one at a time. In particular a possibly negative lower
bound for a block never needs to be multiplied by another such bound.

\begin{lemma}\label{lem:bon}
Both bounding polynomials in~\eqref{eq:bon} have model means between
\(0.98V\) and \(1.02V\). Each monomial uses at most \(L_h\) primes
of block \(h\). In the unit model suppose further that at most
\(s^{1/4}\) residues give hits at \(s\), and all primes used are
sufficiently large. In the expansion in multiplicative characters,
the coefficient of each nonprincipal character of conductor \(f\)
has absolute value at most
\begin{equation}\label{eq:relative}
                             C_* V f^{-1/2}
\end{equation}
for an absolute \(C_*\). All assertions hold after deleting any
primes, using the new survival probability and the same \(L_h\).
\end{lemma}

\begin{proof}
Independence gives \(\E W_h\le\mu_h^{L_h}/L_h!\le V_h e^{-3L_h}\)
since \(V_h\ge e^{-2\mu_h}\). This proves the assertions on means by
summing the relative errors. The binomial coefficients expand as sums
of products of distinct hit indicators.

Fourier coefficients use normalized counting measure. On a product
of unit groups a character is a product of local characters. Its
conductor is the product of the primes where it is nonprincipal. Consider a
character nontrivial at the primes in \(S\) of one block, with
\(a=|S|\) and \(L=L_h\). A contributing monomial must include all
these primes, so \(a>L\) gives zero. Each required prime contributes
a local coefficient of size at most \(\theta_s\).
For \(U_h\) the remaining factor, up to sign, is the mean of the
alternating sum through \(L-a\) on the other primes. For \(W_h\)
it is just the mean of the term at \(L-a\).
When \(a\le L/2\), the same factorial estimate shows that these two
means in absolute value are at most \(2\) and \(1\) times the
survival probability on the other primes, respectively.
When \(a>L/2\), the sum of all absolute means is at most \(e^{\mu_h}\)
for either polynomial. Dividing by \(V_h\) costs at most
\(e^{3\mu_h}\le 2^a\) in this latter bound.

Thus in an active block (\(a>0\)) either coefficient divided by
\(V_h\) is bounded by \(\prod_{s\in S} 4\theta_s\). Inactive blocks
contribute the model means already estimated. In the lower polynomial
the subtraction costs at most one more term per active block, apart
from the summable inactive errors. Absorb this factor into a fixed
constant per active prime. Since \(\theta_s\le 2s^{-3/4}\) and \(f\)
is the product of the active primes, this proves~\eqref{eq:relative}.
Deleting primes only decreases the hit means.
\end{proof}

\subsection{How far to sieve at each position}\label{sec:depth}

We adapt the simultaneous sieve from our earlier
work \cite[Section~6, Lemma~3]{Pairs}, \cite[Section~6]{Three},
\cite[Section~3]{Variation}. The relative character bound
\eqref{eq:relative} lets us use these cutoffs also for products of
primes drawn from a restricted list. Let the large parameter be \(X\),
let \(K=\lceil(\log\log X)^2\rceil\), and suppose each position
\(i=1,\ldots,K\) supplies at most \(R\) residues per prime, with
\(R\ge1\) fixed. At position \(i\) use only primes up to
\[
                 z_i=X^{\gamma/(i+1)^4},\qquad
                 \gamma=\gamma_0/R
\]
with an absolute \(\gamma_0>0\) sufficiently small. We can impose
lower cutoffs and omit primes. Take the union of the hits at each
prime. Put primes in \((z_{h+1},z_h]\) in block \(h<K\) and those
through \(z_K\) in the last block. A prime in block \(h\) sees at
most \(Rh\) residues. By Mertens' estimate, \(\mu_h\ll R(h+1)\)
except that the last bound has an extra \(1+\log\log X\).
Choose the orders \(L_h\) by rounding sufficiently large absolute
multiples of these bounds up to even integers. Every monomial then
has squarefree modulus at most
\begin{equation}\label{eq:level}
        \prod_{h\le K} z_h^{L_h}\le X^{1/12},\qquad
        \log(1/V)\ll R(1+\log\log X)^4 .
\end{equation}
Indeed the exponent costs \(O(\gamma_0\sum_h(h+1)^{-3})\) plus
\(O(\gamma_0(1+\log\log X)/K^3)\). We can thus protect a fixed
initial interval up to a power of \(X\) and still sieve the later
positions enough to control a geometrically weighted tail.

\section{Finding a coefficient that the errors cannot hide}\label{sec:support}

Let \(a\) satisfy the hypotheses of Theorem~\ref{th:quant}. Fix
\(m\ge1\) with \(b^m>\|a\|_\infty\), and take \(q\) as in~\eqref{eq:read}.
Our later construction will have to discard a growing list of inputs
where the coefficient may have changed. A single fixed nonzero
coefficient could always be on that list.

\begin{lemma}\label{lem:support}
There are \(\eta>0\) and \(C_a<\infty\) such that, for every
sufficiently large \(X\), the support of \(a\) through \(X\) contains
at least \(X^\eta\) integers of the form \(dP_1\cdots P_l\), where
\(d\le C_a\), \(1\le l\le C_a\) and the \(P_i>X^\eta\) are distinct
primes. The prime lists can be taken pairwise disjoint.
\end{lemma}

\subsection{Two prescriptions at one prime}

Ringer \cite[Appendix~F.11.1, p.~134]{Ringer} changes a single
prime coordinate so that the central divisor set loses one power
of that prime while the nearby divisor sets stay fixed. In our
earlier work \cite[Section~3.2]{Mass} we applied this shift at a
record prime power to isolate a single signed coefficient.
Here we repeat the construction while excluding previously used
primes to obtain many witnesses with disjoint lists of large prime
factors. The restricted divisor sums go back to Erd\H{o}s
\cite[pp.~222--223]{E68}. We use the averaging method of
Cook \cite[Appendix~A]{Cook} to pass to ordinary integers.

Read the support in increasing order. Take a member \(t_0\) whose
largest prime power \(P=p^\alpha\) exceeds all prime powers dividing
earlier members. Such records are unbounded since an integer with
all prime powers at most \(P\) divides \(\operatorname{lcm}(1,\ldots,P)\).
In particular \(\log t_0=O(P)\) by Chebyshev's bound. Only \(t_0\)
among its supporting divisors contains \(P\), so
\[
                    F_a(t_0)-F_a(t_0/p)=a(t_0).
\]
Use Ringer's shift \(A=p^{\alpha-1}\lfloor p/2\rfloor\), so
\(P/3\le A\le P/2\).
For \(s=i-m\), \(i\ge1\), put
\[
       d_s=t_0+s,\qquad
       d'_s=(t_0+s)p^{v_p(A+s)-v_p(t_0+s)} .
\]
Here \(v_p\) denotes the exponent of \(p\). These targets are positive
for large \(P\). At zero they give \(t_0,t_0/p\). For \(0<|s|<P/3\)
they coincide. Indeed the two inputs agree modulo \(p^{\alpha-1}\)
and neither is divisible by \(P\).

Both targets divide \((t_0+s)(A+s)\). Up to \(s=P^2\) this product has
logarithm \(O(P)\), so \(\tau(d_s)+\tau(d'_s)=\exp(o(P))\) uniformly,
by \(\tau(n)\ll_\epsilon n^\epsilon\) for every \(\epsilon>0\).
Beyond \(P^2\) the product itself suffices as a bound for either
divisor count. The weighted contribution from \(s\ge P/3\) is
therefore \(o(1)\) as \(P\to\infty\). Fix a record so large that
\begin{equation}\label{eq:fixed}
 \dist\left(q\sum_{i\ge1} b^{-i}
          \big(F_a(d_{i-m})-F_a(d'_{i-m})\big),\Z\right)
                         \ge \tfrac12 b^{-m}.
\end{equation}
The isolated term is \(qa(t_0)/b^m\), which has distance at least
\(b^{-m}\) from \(\Z\).

The point of~\eqref{eq:fixed} is that the prescribed divisors alone
give a nonintegral difference. Two actual readings must have integral
difference. If we realize these prescriptions at the small primes
and control the tails, some additional divisor with nonzero
coefficient must therefore occur. We will force it to contain a
new large prime.

\subsection{Realizing the prescriptions}

Fix a large \(J_0>t_0+A+m\), to be chosen before \(X\).
Let \(W\) contain all primes through \((J_0+1)^4\) and no others.
Give each a sufficiently high exponent to exceed its valuation in
every \(t_0+s,A+s\) through position \(J_0\). Choose \(n\) uniformly
in \((X/4,X/2]\) in the class \(t_0\bmod W\). For a second choice
\(n'\) replace only the component at \(p\) by \(A\). At positions
\(i\le J_0\) the entire part of \(n+s\) supported on primes of \(W\)
is \(d_s\), and similarly \(d'_s\) for \(n'\).

Use Section~\ref{sec:depth} with \(R=1\) on each progression
separately. For \(i\le K\) exclude \(n+i-m\equiv0\bmod \ell\) at
primes \(\ell\nmid W\) with \((i+1)^4<\ell\le z_i\). The local space
uses all residues. There are at most \(\ell^{1/4}\) hits per prime.
Survival has probability at least \(V/2\). To see the error explicitly,
group the monomials in~\eqref{eq:bon} by modulus \(l\le X^{1/12}\).
There are at most \(l\) residue classes for each modulus and each
monomial occurs at most \(K+1\) times. Counting one class on the
progression costs \(O(W/X)\) beyond its model probability \(1/l\).
The total error is \(O((K+1)WX^{-5/6})=o(V)\).

We need a divisor estimate uniform as \(J_0\) grows. At position
\(i\le\sqrt X\) put \(y=n+i-m\), \(g=(y,W)\), constant on the
progression. If \(d\mid y/g\) then \((d,W/g)=1\). In this case the
divisibility fixes one class of the progression parameter modulo
\(d\). Drop sieve primes dividing \(d\) and apply the upper bound in
\eqref{eq:bon}. The same counting error works because the remaining
moduli are coprime to \(d\). After conditioning on survival we obtain
\begin{equation}\label{eq:free}
        \Prob\big(\{d\mid y/g\}\mid\text{survival}\big)
             \ll 2^{\omega(d)}/d+O_W(X^{-3/4}).
\end{equation}
Each deleted prime costs at most two in model probability, and
\(V^{-1}=X^{o(1)}\). The implied constant on the first term is absolute.

For \(J_0<i\le K\) any prime factor of \(y/g\) is at most \((i+1)^4\)
or exceeds \(z_i\). For \(K<i\le\sqrt X\) allow all primes.
Use \(\tau(y)\le2\tau(g)\sum_{d\mid y/g,\ d\le\sqrt X}1\) in
\eqref{eq:free}. The errors sum to \(o(1)\) before multiplication by
\(2\tau(g)\). The main sum is bounded by
\(\prod_{\ell\ {\rm allowed},\,\ell\le X}(1+2/(\ell-1))\).
Mertens' estimate gives, for an absolute \(C_1\),
\[
 \E(\tau(y)\mid\text{survival})\ll \tau(g)
 \begin{cases}
      (i+1)^{C_1}& J_0<i\le K,\\
      (\log X)^{C_1}& K<i\le\sqrt X .
 \end{cases}
\]
In the first line the large allowed primes cost a power of
\(\log X/\log z_i=(i+1)^4/\gamma\). For either progression \(g\)
divides \((t_0+s)(A+s)\). Thus the expected absolute tail of
\eqref{eq:read} after \(J_0\) can be made arbitrarily small by first
choosing \(J_0\) large and then \(X\) large. Indeed \(\tau(g)\)
is at most quadratic in \(i\) with the record fixed,
\(b^{-K}\) beats every power of \(\log X\), and beyond \(\sqrt X\)
we use \(\tau(y)\le X+i\).

\subsection{Forcing a new prime}

Through \(J_0\) all factors outside \(W\) exceed \(X^\rho\), where
\(\rho=\gamma/(J_0+1)^4\). We may avoid any given list of at most
\(X^{\rho/2}\) such primes and require the outside part to be
squarefree. Before sieving, the cost by progression counting is
\[
  O_{J_0,W}\left(
      X^{\rho/2}(X^{-\rho}+X^{-1})
      +\sum_{X^\rho<\ell\le\sqrt X}(\ell^{-2}+X^{-1})\right)=o(V).
\]
Here \(\ell\) ranges over primes. Take \(J_0\) so large that the
omitted tail in~\eqref{eq:fixed} is below \(b^{-m}/8\) in absolute
value and that the two actual tails together have expected absolute
size below \(b^{-m}/16\) for large \(X\). We can choose both survivors
avoiding the list with total absolute tail below \(b^{-m}/4\).

If no supporting divisor through \(J_0\) used an outside prime, the
difference of the two integer tests~\eqref{eq:read} would be within
\(3b^{-m}/8\) of the number in~\eqref{eq:fixed}. So some supporting
divisor uses at least one new prime. Its part on \(W\) is bounded
independently of \(X\), and it uses at most \(1/\rho\) other factors.
Add them to the list and repeat. Taking \(\eta=\rho/4\) proves
Lemma~\ref{lem:support}.

\section{Comparing two readings}\label{sec:reading}

We now describe the arithmetic construction before estimating the
probability of realizing it. Keep \(a,b,r,m,q\) as in
Section~\ref{sec:support} and put \(D=rb^m\) for the rest of the
proof. In particular \(D\) is independent of the scale and of the
coefficient we will detect.

\subsection{Making the exceptional inputs common}\label{sec:common}

Suppose many primes \(p\in[Z,2Z]\) have \(E_a(p;Y)\le Z^\sigma\).
Call their set \(\pr_0\). We will specify the scales in
Section~\ref{sec:choice}. For each \(p\) mark the primes in \(\pr_0\)
dividing at least one of its exceptional inputs. This marks at most
\(Z^\sigma\log_Z Y\) primes per row. By averaging, some
\(\rho\in\pr_0\) is marked in at most that many rows. Put
\begin{equation}\label{eq:correction}
 G(n)=a(\rho^r n),\qquad Y_0=Y/(2Z)^r,\qquad
 \mathcal E=\{e\le Y_0:G(e)\ne a(e)\}.
\end{equation}
Then \(|\mathcal E|\le Z^\sigma\). Delete the marked rows for \(\rho\).
For every remaining \(p\) we have
\begin{equation}\label{eq:G}
                  G(p^r n)=G(n)\qquad(n\le Y_0),
\end{equation}
since \(\rho^r n\le Y\) was never exceptional for \(p\).

Thus a single modified sequence has exact symmetries and a single
error set. We have no rationality statement for \(L_b(G)\).
What we have instead, for \(y_+,y_-\le Y_0\), is
\begin{equation}\label{eq:agree}
 F_a(y_+)-F_a(y_-)=F_G(y_+)-F_G(y_-)
 \quad\text{if}\quad
 \ind_{e\mid y_+}=\ind_{e\mid y_-}\quad(e\in\mathcal E).
\end{equation}
When \(e\) is small we can force agreement by giving the arguments
the same remainder modulo \(e\). A large \(e\) will usually divide
neither. This is the reason for always using two readings
of~\eqref{eq:read}.

\subsection{The two central values}

Suppose we have found \(t\) with \(F_G(t)=G(t)\ne0\). Use only
remaining primes coprime to \(t\) and all members of \(\mathcal E\).
Take products \(x,y,u\) of these primes with \(x,y>1\) squarefree,
\((x,y)=(xy,u)=1\). We will require \(x\equiv y\) modulo a large
modulus. Set
\begin{equation}\label{eq:pair}
              n_+=t x^D u^D,\qquad n_-=t x^{D-1}y u^D.
\end{equation}
The two integers agree modulo that modulus. Yet, provided both
are at most \(Y_0\),
\begin{equation}\label{eq:center}
             F_G(n_+)\equiv G(t),\qquad F_G(n_-)\equiv0
                              \pmod{b^m}.
\end{equation}
At the plus sign an exponent \(De\) gives \(b^m e\) full periods
and the extra copy of Section~\ref{sec:short}. At the minus sign
any prime of \(x\) has exponent \(D-1\), giving exactly \(b^m\)
periods. For instance, with \(r=b=2\) and \(m=1\), replacing
\(x^4\) by \(x^3y\) preserves the prescribed remainders and removes
the fifth choice of exponent at each prime of \(x\). For a local
example, \(t=6,\ x=5,\ y=41,\ u=1\) give \(3750\) and \(30750\),
equal modulo \(36\). Three positions later both arguments are
divisible by \(9\). An error at \(9\) contributes to each reading,
then disappears on subtraction.

\subsection{Why use a second family of readings?}

Place \(n_\pm\) at position \(m\) of the two readings.
For \(1\le j\le J\), \(j\ne m\), we would like their other divisor
sums to agree modulo \(b^j\). In Section~\ref{sec:short} we found
primes with a prescribed root. Our present list could avoid all
such primes. For example \(U^4+1\) has no roots at primes
\(3\bmod 4\). We introduce a second variable \(v\), also a product
of primes satisfying~\eqref{eq:G}. The extra variable permits us
to find a root at \emph{each} sufficiently large prime on the list.

For each such \(j\), write \(w_\pm=n_\pm+j-m\) and introduce
\(j\) secondary pairs
\begin{equation}\label{eq:secondary}
            z_{\pm,j,k}= w_\pm v^{rbk},\qquad 1\le k\le j.
\end{equation}
For example, at \(p=7\) we cannot make \(u^4+1\) vanish. But we
can make \((u^4+1)v^4+1\) vanish by taking \(u=v=2\). This is the
next position after a secondary center with \(j-m=1\), \(rbk=4\)
and \(n_\pm\equiv u^4\bmod 7\). In general, dividing by \(v^{rbk}\)
leaves two variable terms with nonzero sum \(m-j\). We count the
solutions in Section~\ref{sec:prescribe}.

Thus we can force divisibility at the nearby positions of the
secondary pairs. The next lemma explains how the \(j\) central
differences modulo \(b^j\) then determine the original difference.

\begin{lemma}\label{lem:interp}
Suppose \(w v^{rbj}\le Y_0\) and all prime factors of \(v\) satisfy
\eqref{eq:G}. Then
\begin{equation}\label{eq:interp}
  F_G(w)\equiv\sum_{k=1}^j(-1)^{k-1}\binom jk F_G(w v^{rbk})
                         \pmod {b^j}.
\end{equation}
There is no coprimality requirement on \(w,v\).
\end{lemma}

\begin{proof}
At a prime \(p^e\) exactly dividing \(v\), the exponents of \(p\)
in a divisor of \(wv^{rz}\) range from zero to \(v_p(w)+rez\).
In each residue class modulo \(r\) the count is its initial count
plus \(ez\). By~\eqref{eq:G} we can reduce all these exponents to
their least residues without changing \(G\) on the divisor. Fixing
the other part of the divisor and the residues, multiply the affine
counts. Summing gives an integer polynomial in \(z\) for
\(0\le z\le bj\). Upon setting \(z=bk\), all terms of degree at
least \(j\) vanish modulo \(b^j\). Taking a \(j\)-th finite
difference gives~\eqref{eq:interp}, without division.
\end{proof}

For \(j=2\), for example, the two observations at \(k=1,2\)
determine the one at zero as twice the first minus the second
modulo \(b^2\). The degree of the original polynomial can be very
large. It is the factor \(b\) in the sampling step that makes two
observations sufficient.

\subsection{The requirements on a successful choice}\label{sec:requirements}

Take \(J>m\). The following table lists the arguments at position \(i\)
in~\eqref{eq:read}. The short part includes the center.
\[
 \begin{array}{lccc}
 \toprule
    \text{pair}&\text{argument}&\text{center position}&\text{short part}\\
 \midrule
    \text{primary}&n_\pm+i-m&m&1\le i\le J\\
    \text{secondary }(j,k)&z_{\pm,j,k}+i-j&j&1\le i\le4J\\
 \bottomrule
 \end{array}
\]
All starting points are to be sufficiently large for~\eqref{eq:read},
and all short arguments at most \(Y_0\). We need three properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=3pt]
\item At each short position of each pair, the two divisibility
indicators agree for every \(e\in\mathcal E\).
\item At position \(i\ne j\) in the short part of a secondary
pair, \(i\) distinct primes satisfying~\eqref{eq:G} divide both
arguments to exact exponent \(rb-1\).
\item In each pair the sum of the absolute values of the two tails in
\eqref{eq:read}, including \(q\), is less than \(b^{-m}\) for the
primary pair and less than \(b^{-J}\) for every secondary pair.
\end{enumerate}
These requirements yield a contradiction. Subtract the secondary
readings and use~\eqref{eq:agree}. By (b) the terms at all short
positions except \(j\) are integral, by grouping complete periods.
The remaining short term is a multiple of \(b^{-j}\). Since the
tail difference is smaller than \(b^{-J}\le b^{-j}\), that term
must also be integral. As \((q,b)=1\), this says
\[
                F_G(z_{+,j,k})\equiv F_G(z_{-,j,k})\pmod{b^j}.
\]
Now~\eqref{eq:interp} gives \(F_G(w_+)\equiv F_G(w_-)\pmod{b^j}\).
Thus in the primary subtraction all short terms except position
\(m\) are integral. By~\eqref{eq:center} the term at \(m\) is at
distance at least \(b^{-m}\) from \(\Z\), since
\(0<|G(t)|<b^m\). This contradicts (c).

\section{Size of the construction}\label{sec:choice}

Here and below the \emph{shorter range} refers to~\eqref{eq:poly}
and the \emph{fewer exceptions} case to~\eqref{eq:few}. The actual
congruences are the same. We give all sizes together to make clear
which choices must be uniform.

First choose the divisor \(t\) and the list of usable primes.
Reserve primes for a modulus \(Q\) to impose the secondary
congruences. On the same list choose a modulus \(M\) to match small
errors. Find \(x,y\) equal modulo \(MQ\), then remove the prime
factors of \(Qxy\) from the list. After prescribing residue classes
for \(u,v\) modulo \(Q\), we fix \(v\) and make the final random
choice of \(u\).

\subsection{Two choices of parameters}

Put \(T=\log Z\), \(A_0=20(D+1)\), and use \(\eta\) from
Lemma~\ref{lem:support}. Let \(N,N'\) count the prime factors used for
\(u,v\), respectively, with repetition. A modulus \(Q\le Z^B\)
will impose (b) of Section~\ref{sec:requirements}. A product of
\(L\) primes will suffice for each of \(x,y\) before canceling common
factors. Through position \(H\) we will bound divisor counts. Beyond
\(H\) mere size suffices. Round numbers of factors and positions up.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 &Shorter range&Fewer exceptions\\
\midrule
\(J\)&large fixed integer&\(\lceil T^4\rceil\)\\
\(B\)&\(J^6\)&\(T^{17}\)\\
\(L\)&\(J^{18}\)&\(\lceil T^{110}\rceil\)\\
\(N'\)&\(J^{18}\)&\(\lceil T^{25}\rceil\)\\
\(N\)&\(J^{22}\)&\(\lceil T^{120}\rceil\)\\
\(H\)&\(\lceil 10A_0NT\rceil\)&\(\lceil T^{124}\rceil\)\\
\(Y\)&\(Z^{2A_0 N+2r+10}\)&\(\exp(T^{126})\)\\
\bottomrule
\end{tabular}
\end{center}
The margins have simple purposes. We need \(L\) to exceed the
logarithm to base \(Z\) of the modulus used to match \(x,y\).
The two sampling lengths must dominate \(B\), and \(N\) must dominate
\(L+JN'\) since a secondary argument contains \(v^{rbk}\).
In particular, if \(t\le Z^{O_a(1)}\), every argument through \(H\)
is positive and at most
\begin{equation}\label{eq:size}
                             Z^{A_0 N}<Y_0
\end{equation}
for large \(J\) and then large \(Z\). Indeed a product of \(l\)
input primes is at most \((2Z)^l\), and \(rb\le D\).

For the shorter range set \(R=10D J^2\), take
\(\gamma=\gamma_0/R\) from Section~\ref{sec:depth}, and put
\begin{equation}\label{eq:beta}
 \beta=\min\left(\frac{\eta}{2},\frac{\gamma}{2(4J+1)^4}\right),
 \qquad \sigma=\delta=\beta/4 .
\end{equation}
We take \(0<\eps\le1\) without loss of generality. Fix \(J\) large
in terms of the initial data and \(\eps\), before letting \(Z\)
increase. In particular the constants in the first conclusion of
Theorem~\ref{th:quant} are \(C=2A_0N+2r+10\) and \(\delta\)
from~\eqref{eq:beta}. The bounds below will justify that order. For fewer exceptions
put \(\beta=1/2,\ \sigma=c\).
Suppose the relevant conclusion fails at arbitrarily large \(Z\),
with \(Y,\sigma\) as above. Then \(\pr_0\) of Section~\ref{sec:common}
has size at least \(\eps Z/\log Z\) or \(Z^{1-c}\), respectively.

\subsection{Choosing the starting divisor and the prime list}

Make the correction~\eqref{eq:correction} and apply
Lemma~\ref{lem:support} with \(X=Z\) in the shorter range and
\(X=Z^{(1+c)/\eta}\) for fewer exceptions. In either case
\(Z^\sigma<X^\eta\), so some member supplied by the lemma lies
outside \(\mathcal E\). Take its least divisor \(t\) with \(G(t)\ne0\).
We have
\[
     F_G(t)=G(t),\qquad t\le X,\qquad \tau(t)\ll_a 1 .
\]
The implicit constant here and below may include \(b,r\). In the
shorter range every prime of \(t\) is bounded by \(C_a\) or is
larger than \(Z^\eta\). This separation will keep small discrepancies
from hiding in the factor \(t\).

Delete \(\rho\) and all primes dividing \(t\) or any member of
\(\mathcal E\). Including the marked rows, we have lost
\(O_a(1+Z^\sigma\log_Z Y)\) primes. Call the remaining set \(\pr\).
Even after a further \(O(J^4+L)\) deletions we have
\begin{equation}\label{eq:population}
      |\pr'|\ge \eps Z/(3\log Z) \quad\text{or}\quad
      |\pr'|\ge Z^{1-2c},
\end{equation}
respectively, for the reduced list \(\pr'\).

\subsection{Matching the two products}\label{sec:match}

Select \(i\) fresh primes of \(\pr\) for each triple \((j,k,i)\)
in~\eqref{eq:secondary} with \(1\le i\le4J\), \(i\ne j\).
We call them the assigned primes. There are \(O(J^4)\) of them.
Let \(Q\) be the product of their \(rb\)-th powers. Then \(Q\le Z^B\).
Section~\ref{sec:characters} will make the choice so that primes
sampled from the list give nearly uniform products modulo \(Q\).

We need a second modulus \(M\) to match small discrepancies.
In the shorter range put
\[
       P_i=(C_2 R(i+1))^4,\qquad
       \mathcal B_0=\{s\text{ prime}:s\le P_{4J}\},
\]
where \(C_2\) is a large constant depending only on \(D,\eps,C_a\).
For fewer exceptions put in \(\mathcal B_0\) all primes through
\(T^{100}\), all primes dividing \(t\) through \(Z^{1/2}\), and
a further \(O(T^4)\) primes through \(Z^{1/2}\) chosen in
Section~\ref{sec:bias}. Set
\begin{equation}\label{eq:M}
                   M=t\prod_{s\in\mathcal B_0}
                                 s^{\lceil 2\log_s Z\rceil}.
\end{equation}
The list \(\pr\) is coprime to \(M\). We have \(\log_Z M=O(J^{12})\)
or \(O_a(T^{100})\), respectively, since each extra factor costs at
most three on this scale. Both choices are made using \(\pr\)
before the further deletions in~\eqref{eq:population}.

Form all squarefree products of \(L\) primes in \(\pr\) outside \(Q\).
By unique factorization and \(\binom nl\ge(n/l)^l\) there are at least
\(Z^{L/2}>MQ\) of them. Take two different products equal modulo
\(MQ\) and cancel their common factors, which are units there.
The results \(x,y\) are nonempty, disjoint products, still equal
modulo \(MQ\). Delete all primes dividing \(Qxy\) from \(\pr\) to
obtain \(\pr'\). We now sample \(u,v\) as products of \(N,N'\)
independent uniform draws from \(\pr'\), with replacement.
Each pair in Section~\ref{sec:requirements} agrees modulo \(MQ\)
regardless of the draws.

\section{Products of primes in a prescribed class}\label{sec:characters}

The list of primes came from the coefficients and could be biased
towards certain residue classes. We cannot simply treat the products
as uniform at every modulus. We first choose \(Q\) to avoid the most
serious biases. For other moduli we will bound a sum of errors,
weighted by how strongly each character enters the sieve.

\subsection{A moment bound and the choice of assigned primes}

Extend characters by zero on nonunits. For either list
\(\mathcal U=\pr,\pr'\) put
\(\alpha_{\mathcal U}(\chi)=|\mathcal U|^{-1}\sum_{p\in\mathcal U}\chi(p)\).
Write \(\alpha,\alpha'\) for these respective means. A star on a sum
denotes primitive characters, including the trivial character at
conductor one. For \(F\ge1\) put \(l=\max(1,\lceil2\log_Z F\rceil)\).
The multiplicative large sieve \cite[Theorem~4]{Vaughan} gives
\begin{align}
 \sum_{f\le F}\ \sideset{}{^*}\sum_{\chi\bmod f}
     |\alpha_{\mathcal U}(\chi)|^{2l}
 &\ll ((2Z)^l+F^2)\,l!\,|\mathcal U|^{-l} \notag\\
 &\le
 \begin{cases}
   O_{l,\eps}(T^l)&\text{in the shorter range},\\
   Z^{2c_0 l}&\text{for fewer exceptions},
 \end{cases}
 \qquad c_0=\frac1{10^4 rb}.
 \label{eq:moment}
\end{align}
In the second line we take \(l\le N\). Indeed, apply the sieve to
the probability mass function of a product of \(l\) draws. Its squared
norm is at most its largest atom, at most \(l!|\mathcal U|^{-l}\)
by unique factorization. For the second bound use \(c_0=1000c\)
and \(\log N=o(T)\).

In the shorter range take \(l_0=\lceil2(B+1)\rceil\) and
\(\lambda=1/(100l_0)\). By~\eqref{eq:moment} at most \(Z^{1/10}\)
primitive characters of conductor at most \(Z^{B+1}\) have
\(|\alpha|>Z^{-\lambda}\). Avoid every prime factor of their
conductors when choosing the assigned primes. This excludes
at most \((B+1)Z^{1/10}\) candidates. After the deletions giving
\(\pr'\), we have for primitive \(\chi\bmod f\)
\begin{equation}\label{eq:marker1}
        f\le Z^{B+1},\ (f,Q)>1
                        \quad\Longrightarrow\quad
        |\alpha'(\chi)|\le 2Z^{-\lambda}.
\end{equation}

For fewer exceptions we instead arrange
\begin{equation}\label{eq:marker2}
        (f,Q)>\sqrt f
                        \quad\Longrightarrow\quad
        |\alpha'(\chi)|\le 0.51 .
\end{equation}
Choose the assigned primes uniformly without replacement from
\(\pr\). We need consider only \(Z\le f\le Z^{2B}\).
In a dyadic interval \(F/2<f\le F\) meeting this range,
\eqref{eq:moment} gives at most \(F^{16c_0}\) characters
with \(|\alpha|>1/2\), since \(l\le 2\log_Z F+1\) and the cost of
the threshold is \(4^l\). For a given \(f\), the event in
\eqref{eq:marker2} requires at least
\[
                        \frac{\log f}{2rb\log(2Z)}
\]
distinct primes of \(f\) to be drawn. There are at most \(2B\)
candidate factors of \(f\) and \(O(J^4)\) draws. For the ceiling
\(k\) of this lower bound the union bound gives probability at most
\((O(B J^4)/|\pr|)^k\le f^{-1/(4rb)}\) for large \(Z\).
The sum over dyadic intervals tends to zero. Fix a successful \(Q\).
In both cases the subsequent deletions change any mean by
\(O((J^4+L)/|\pr|)\), which justifies the margins in
\eqref{eq:marker1} and~\eqref{eq:marker2}.

\subsection{Biases at small primes in the thinner list}\label{sec:bias}

This step is needed only for fewer exceptions. A character whose
values on the list are nearly constant can retain a large mean even
after many draws. We show that setting aside a short list of primes
for the matching modulus \(M\) handles all such characters together.

\begin{lemma}\label{lem:concentrated}
There is a set of \(O(T^4)\) primes through \(Z^{1/2}\) such that
\[
       \sum_{\substack{1<f\le Z\\ f\ {\rm admissible}}}
       \ \sideset{}{^*}\sum_{\substack{\chi\bmod f\\
                          |\alpha'(\chi)|>1-T^{-4}}} f^{-1/2}=o(1).
\]
Here admissible means squarefree, with all prime factors in
\((T^{100},Z^{1/2}]\) outside the set. The choice uses only \(\pr\)
and works for every allowed subsequent deletion.
\end{lemma}

\begin{proof}
Use \(|\alpha|>1-2T^{-4}\) on the original list. This includes every
character in question. Work in \(F/2<f\le F\), truncated at \(Z\),
with \(T^{100}\le F\le 2Z\), before any primes are set aside.
View each character as a set of prime factors of its conductor, keeping
different characters separate. Assign it a weight in \([0,F^{-1/10}]\)
with total weight at most one at each prime.

The point of the weights is to distinguish two reasons for many
biased characters. If many share a prime, we can set that prime
aside. If they are spread out, we can multiply characters on disjoint
sets of primes to get too many large means in~\eqref{eq:moment}.

We claim that the sum of weights is at most \(4T^2\).
Otherwise take \(k=\max(1,\lfloor T/\log F\rfloor)\), so that
\(Z^{1/2}\le F^k\le2Z\). Form ordered \(k\)-tuples of characters with
disjoint sets of prime factors. At each choice at most
\(k\log F/(100\log T)\le2T\) prime factors are already used. Thus
at most \(2T\) weight has been lost, leaving at least \(F^{1/10}\)
choices. We obtain at least \(F^{k/10}\) tuples.

Each product is primitive of conductor at most \(2Z\) and has mean of
absolute value at least \(1/2\). Indeed rotate each character by a
constant phase to give positive mean. Its mean square distance from
one is at most \(4T^{-4}\). By telescoping the product, its mean
absolute distance from one is at most \(2k/T^2\). Removing the phases
preserves the absolute mean. Given the product, we can recover a tuple
by assigning each local character to one of the \(k\) positions,
with at most
\[
                   k^{k\log F/(100\log T)}\le F^{k/100}
\]
possibilities. Hence there are at least \(F^{0.09k}\ge Z^{0.045}\)
distinct products, contradicting~\eqref{eq:moment} at \(2Z\) with
\(l=3\).

Now increase the weights successively until each reaches its cap
or some prime in its conductor has total weight one. The primes
with total weight one number \(O(T^3)\), since each character
uses \(O(T)\) primes. Set them aside. All surviving characters are at
their cap, so there are at most \(4T^2 F^{1/10}\). The union of the
sets removed over the \(O(T)\) intervals has the required size.
The sum in the lemma is \(O(T^2\sum_F F^{-0.4})=o(1)\), summing
over dyadic \(F\ge T^{100}\).
\end{proof}

\subsection{What remains after conditioning}\label{sec:conditional}

For a product of \(n=N,N-1,N',N'-1\) draws from \(\pr'\), any
prescribed unit class modulo \(Q\) has probability
\begin{equation}\label{eq:uniform}
                        (1+o(1))/\varphi(Q).
\end{equation}
In fact, in character inversion the principal mean is one. Every
other character modulo \(Q\) has the same mean as its primitive
character since the list avoids \(Q\). The sum of their \(n\)-th
powers in absolute value is at most \(Q(2Z^{-\lambda})^n\) or
\(Q(0.51)^n\), respectively, by~\eqref{eq:marker1} or
\eqref{eq:marker2}. Both tend to zero by the lengths in
Section~\ref{sec:choice}. In particular in the shorter range
\(\lambda(N'-1)>2(B+1)\) for large \(J\).

Recall that a character induced at a larger modulus agrees with
its primitive representative on units but is zero on all nonunits
of that modulus. Its conductor is the modulus of the primitive
representative. Let \(U\) be the product of \(n=N\) or \(N-1\) draws, conditioned
on an arbitrary unit class modulo \(Q\). Put \(F_{\max}=Z^{N/8}\).
For primitive \(\chi\bmod f\), \((f,Q)=1\), \(f\le F_{\max}\), let
\(B_\chi\) be the supremum of \(|\E\chi_d(U)|\) over the characters
induced by \(\chi\) at moduli \(d\le F_{\max}\) coprime to \(Q\),
and over the conditioning class. Lifts matter because a divisibility
test later requires \(U\) to be a unit modulo all of \(d\).
Write \(S(F)=\sum_{f\le\min(F,F_{\max}),\,(f,Q)=1}\sum_\chi^* B_\chi\).
In sums involving \(B_\chi\) these conductor restrictions are understood.

The three weights below reflect three uses of character inversion.
We need an unweighted bound for an individual congruence, a weight
\(f^{-1/2}\) from the sieve to estimate survival, and a bound with
\(f^{-1/4}\) after summing over many small divisors at once.

\begin{lemma}\label{lem:means}
In the shorter range, for every fixed \(P_0\ge1\),
\begin{equation}\label{eq:mshort}
 S(F_{\max})\ll_{N,\eps} T^N,\qquad
 \sum_{f\ge P_0}\ \sideset{}{^*}\sum_{\chi\bmod f}f^{-1/4}B_\chi
                 \ll_\eps P_0^{-1/4}+o(1).
\end{equation}
The constant on \(P_0^{-1/4}\) is independent of \(J\).
For fewer exceptions, for \(F\ge1\),
\begin{equation}\label{eq:mlong}
 S(F)\ll Z^{2c_0}+F^{20c_0},\qquad
 \sum_f\ \sideset{}{^*}\sum_{\chi\bmod f} f^{-1/4}B_\chi
                           \ll Z^{2c_0}.
\end{equation}
In the latter case, over the admissible conductors of
Lemma~\ref{lem:concentrated} with the same prime restrictions but
extended up to \(Z^{T^{15}}\),
\begin{equation}\label{eq:msieve}
        \sum_{\substack{1<f\le Z^{T^{15}}\\ f\ {\rm admissible}}}
             \ \sideset{}{^*}\sum_{\chi\bmod f} f^{-1/2}B_\chi=o(1).
\end{equation}
\end{lemma}

\begin{proof}
Let \(U_0\) denote the product before conditioning on
\(U_0\equiv h\bmod Q\). Orthogonality gives
\[
 \E\chi_d(U)=
 \frac{\sum_{\psi\bmod Q}\overline{\psi(h)}\,
                 \E[(\chi_d\psi)(U_0)]}
      {\varphi(Q)\Prob(U_0\equiv h\bmod Q)} .
\]
By~\eqref{eq:uniform} the denominator is \(1+o(1)\).
Writing a star on a character for its primitive representative gives
\begin{equation}\label{eq:sup}
 B_\chi\le 3\sum_{\psi\bmod Q}
             \left(|\alpha'((\chi\psi)^*)|^n+Z^{-n/3}\right).
\end{equation}
Indeed a lift changes a single mean by \(O(N/|\pr'|)\), since at
most \(N\) additional primes of the list can divide \(d\). If the
primitive mean has modulus at least \(Z^{-1/2}\), the relative
change after taking the \(n\)-th power is \(o(1)\). Otherwise the
lifted power is at most \(Z^{-n/3}\). This works simultaneously for
every lift. The errors summed without weights are
\(O(Z^{B+N/4-n/3})=o(1)\). The primitive characters in the main
sum are distinct as \(\chi,\psi\) vary, by separating the primes
of \(Q\) from the others.

\smallskip\noindent\emph{Shorter range.}
All combined conductors are at most \(Z^{B+N/8}\). In~\eqref{eq:moment}
the required \(2l\) is at most \(n\), so the unweighted bound follows,
and \(f>Z^{1/4}\) costs \(o(1)\) in the weighted sum. For
\(f\le Z^{1/4}\), nonprincipal \(\psi\) cost \(o(1)\) even together
by~\eqref{eq:marker1}. For principal \(\psi\) bound the \(n\)-th
power by the square. Between \(T^{100}\) and \(Z^{1/4}\), the
large sieve with \(l=1\) costs \(O_\eps(T)\) before the weight
\(T^{-25}\).

For \(f\le T^{100}\) we need a bound independent of \(T\).
Take a fixed smooth nonnegative function \(g\) supported in
\([1/2,3]\), at least one on \([1,2]\). Use the measure assigning
mass \(g(k/Z)\Lambda(k)/Z\) to \(k\), with \(\Lambda\) the von
Mangoldt function. The primitive characters in this range have
bounded squared norms and mutual inner products \(O(T^{-300})\)
by the smoothed Siegel--Walfisz theorem
\cite[Theorem~11.2]{Petrow}. Indeed distinct primitive characters
have nonprincipal quotient modulo their least common multiple,
at most \(T^{200}\). Sum the estimate over reduced residue classes.
There are \(O(T^{200})\) characters, so the Gram matrix has bounded
row sums in absolute value. The density of the uniform law on
\(\pr'\) relative to this measure has squared norm at most
\(Z/(|\pr'|T)\ll_\eps1\). Bessel's inequality with the Gram matrix
bound now gives \(\sum|\alpha'(\chi)|^2\ll_\eps1\) here.
This proves~\eqref{eq:mshort}.

\smallskip\noindent\emph{Fewer exceptions.}
By~\eqref{eq:marker2}, terms with combined conductor \(g\)
satisfying \((g,Q)>\sqrt g\) have primitive mean of modulus
at most \(0.51\). It matters here that \(g<Q^2\). By distinctness there are
at most \(Q^4\) terms, and \(Q^4(0.51)^n=o(1)\).
For the others \(g=f(g,Q)\le f^2\).
Use~\eqref{eq:moment} up to \(\min(F^2,Q F_{\max})\), so \(2l\le n\).
If \(F\le Z^{1/4}\) take \(l=1\). Otherwise
\(l\le 4\log_Z F+1\le8\log_Z F\).
This gives the first estimate in~\eqref{eq:mlong}. Summation over
dyadic intervals with the weight \(f^{-1/4}\) gives the second,
and with \(f^{-1/2}\) gives \(o(1)\) for \(f>Z\).

For~\eqref{eq:msieve} it remains to treat \(1<f\le Z\). The primes
of \(Q\) are at least \(Z\) and coprime to \(f\). Any nonprincipal
\(\psi\) then has conductor greater than \(f\), apart from possible
equality at \(Z\), excluded by coprimality. Hence the combined
conductor satisfies the strict inequality in~\eqref{eq:marker2}.
For principal \(\psi\) the means at most \(1-T^{-4}\) in absolute
value contribute \(O(Z^2\exp(-n/T^4))=o(1)\). Apply
Lemma~\ref{lem:concentrated} to the remaining means.
\end{proof}

\section{Prescribing the secondary positions}\label{sec:prescribe}

We can now complete the choices in Section~\ref{sec:match}, using
Lemma~\ref{lem:concentrated} for the additional primes of
\(\mathcal B_0\) in the second case. We choose one unit class for
each of \(u,v\bmod Q\). For a prime \(p\) assigned to \((j,k,i)\)
we require exact valuation \(rb-1\) there, and no divisibility by
\(p\) at \emph{any other} primary or secondary position through \(H\).
This last requirement frees the tails from all the primes of \(Q\).

\subsection{Two variables at one prime}

Put \(h=j-m\ne0\). Since \(x\equiv y\bmod Q\), both signs impose
the same equation at \(p\), namely
\begin{equation}\label{eq:curve}
                     t(xu)^D+(i-j)v^{-rbk}=-h\pmod p .
\end{equation}
The example at seven in Section~\ref{sec:reading} takes \(t=x=1\)
locally, \(D=rb=4\), \(m=1,\ j=2,\ k=1,\ i=3\). Lifting
\(u=v=2\) to \(u=72,\ v=2\) gives exact valuation three before
excluding the other positions.

In general there are \(p+O_{D,r,b}(J\sqrt p)\) unit pairs solving
\eqref{eq:curve}.
For clarity, scale the two summands to add to one. The number of
preimages of a nonzero element under the \(D\)-th power map is the
sum there of all characters whose order divides \(D\). Use the
same formula for the other power, including the fixed scalings as
unit phases. Summing over the first summand gives Jacobi sums.
The trivial pair gives \(p-2\) and each of the other \(O_{D,r,b}(J)\)
terms has size at most \(\sqrt p\)
\cite[Corollary~2.5 and Theorem~2.6]{Conrad}.

On this curve a second secondary zero at \((j',k',i')\) would give
\[
       (j'-j)v^{rbk'}-(i-j)v^{rb(k'-k)}+i'-j'=0\pmod p.
\]
If \(j'\ne j\) the first exponent is strictly largest. If \(j'=j\)
the expression is nonzero as a Laurent polynomial unless both other
indices agree as well. A primary zero gives a nonconstant term
\(-(i-j)v^{-rbk}\) plus a constant. All index differences are
smaller than \(p\). Thus each other position excludes \(O_{D,r,b}(J)\)
pairs, since \(u\) has at most \(D\) choices for each \(v\).
The total \(O_{D,r,b}(J^3H)\) is \(o(p)\) in both ranges.
Choose an allowed pair. The derivative in \(u\) is a unit. With
\(v\) lifted arbitrarily, lift \(u\) so the assigned argument
vanishes modulo \(p^{rb-1}\) and misses the root modulo \(p^{rb}\).
Combine all prescriptions by the Chinese remainder theorem to give
\(u_0,v_0\bmod Q\). This proves property (b) of
Section~\ref{sec:requirements} whenever these classes are attained.

\subsection{Fixing the secondary multiplier}

For the tails, after \(v\) is fixed each argument has the form
\(A u^D+B'\). We want the greatest common divisor of \(A,B'\)
to divide \(t\), so the part forced before drawing \(u\) has bounded
divisor count. In particular require
\begin{equation}\label{eq:v}
       p\nmid (j-m)v^{rbk}+i-j
       \qquad(p\mid xy,\quad 4J<i\le H)
\end{equation}
for all secondary pairs.

Condition \(v\) on its class by~\eqref{eq:uniform}. For any \(p\mid xy\)
a specified unit class modulo \(p\) has conditional probability at
most \(Z^{-1+o(1)}\) in the shorter range or
\(O(Z^{-1+20c_0})\) for fewer exceptions. Indeed, invert characters
modulo \(Qp\) and divide by~\eqref{eq:uniform}. This costs
\(O(1/\varphi(p))\) times the sum of the \(N'\)-th powers of the
absolute means. All draws avoid \(Qp\), so these are primitive means.
In the shorter range~\eqref{eq:moment} through \(Qp\) gives a fixed
power of \(T\). In the other case the terms covered
by~\eqref{eq:marker2} cost \(O(Q^4(0.51)^{N'})\) in the sum. The
remaining conductors are at most \(p^2\), so~\eqref{eq:moment} gives
\(O(Z^{20c_0})\). Each restriction in~\eqref{eq:v} forbids \(O_{r,b}(J)\)
classes, and the number of restrictions grows at most polynomially
in \(T\). Fix a successful \(v\).

For the secondary tails the primes of \(v\) cannot divide the
constant term, since \(0<i-j<Z\). For the primary tails
\(0<i-m<Z\) similarly excludes the primes of \(x,y\).
Thus the claimed content bound holds. The tail constants are
nonzero since \(v>H\).

\section{Divisors after the congruence conditions}\label{sec:divisors}

Only \(u\) remains to be chosen. We condition it on
\(u\equiv u_0\bmod Q\) throughout this section. We must both
control the tails and make every short pair agree on divisibility
by the errors in \(\mathcal E\). The same sieve serves both purposes.

\subsection{The surviving products}

At each position \(i\) there are at most \(10J^2\) polynomials
\(A u^D+B'\) from the table in Section~\ref{sec:requirements}.
Divide each by its content \((A,B')\), giving a primitive polynomial
\(Y_i(u)\), where the choice of reading is left implicit.
At any prime \(s\) it has at most \(D\) unit roots. Indeed a unit
root needs both reduced coefficients to be units.
In the shorter range use Section~\ref{sec:depth} with \(X=Z\)
and \(R=10D J^2\). Exclude the unit roots of all these polynomials
at position \(i\) whenever
\[
       1\le i\le K,\qquad P_i<s\le z_i.
\]
For a given \(s\) the union has size at most \(s^{1/4}\), since if
the last contributing position is \(i\) there are at most \(Ri\)
roots. In the case of fewer exceptions exclude roots through position
\(4J\) at every \(s\le Z^{1/2}\) outside \(\mathcal B_0\).
Here the union has size \(O_D(J^3)\le s^{1/4}\) since \(s>T^{100}\).
We include even the centers. Small primes dividing an error must
be accounted for there as well.

Let \(\mathcal S\) denote survival and \(V\) its independent model
probability on the unit groups. All these primes are smaller than
\(Z\), so every draw is a unit. For fewer exceptions one block
suffices. Its hit mean is \(O_D(T^{12}\log T)\) by Mertens' estimate.
Take the least even order at least \(T^{14}\). Thus every monomial
in~\eqref{eq:bon} has modulus at most \(Z^{T^{15}}\), and
\(\log(1/V)=O_D(T^{12}\log T)\). In the shorter range the bounds
are~\eqref{eq:level}. The following comparison includes the cost
of the prescribed class.
\begin{equation}\label{eq:survival}
       V/2\le \Prob(\mathcal S\mid u\equiv u_0\bmod Q)\le 2V .
\end{equation}
In fact, compare both polynomials in~\eqref{eq:bon} with their
constant coefficients. By Lemma~\ref{lem:bon} the cost relative
to \(V\) is at most \(C_*\sum_{f>1}\sum_\chi^* f^{-1/2}B_\chi\)
over conductors appearing. In the shorter range these exceed
\(P_1\), so~\eqref{eq:mshort} makes this less than \(1/4\) for
\(C_2\) large depending only on the initial data and \(\eps\).
For fewer exceptions it is \(o(1)\) by~\eqref{eq:msieve}.
The conductor of any term divides some monomial modulus since
unused coordinates have zero mean against a nonprincipal character.

The argument works also with one prime slot fixed at any member of
\(\pr'\). This translates the prescribed class and the local root
sets by units and uses \(N-1\) draws. By~\eqref{eq:uniform},
\eqref{eq:survival} and Bayes' rule, conditional on both restrictions,
\begin{equation}\label{eq:slot}
   \Prob(\text{a given slot has a specified value}
             \mid u\equiv u_0\bmod Q,\ \mathcal S)
                   \ll 1/|\pr'| .
\end{equation}
The factor \(V\) has canceled. Each nonzero tail constant has
\(O_{a,r,b}(N)\) prime divisors in the input range by its size.
The number of slots and tail constants is at most polynomial in
\(T\). Hence with conditional probability \(1-o(1)\) no prime of
\(u\) divides any tail argument through \(H\).

\subsection{A weighted sum of small divisors}\label{sec:weight}

We next ensure small divisor counts at all positions of the tails,
starting at \(J+1\) for the primary readings and \(4J+1\) for the
secondary ones. The same estimate works in the two ranges. In the
shorter range, for \(i\le K\) allow only primes \(s\le P_i\) or
\(s>z_i\). At all other positions and in the case of fewer exceptions
allow all primes. Every factor of \(Y_i(u)\) on a surviving product
is allowed. Write \(\Omega\) for the prime factor count with
multiplicity. For a tail position put
\begin{equation}\label{eq:weight}
  W_i(u)=\sum_{\substack{d\le Z^{N/16},\ (d,Q)=1\\
                        s\mid d\ \Rightarrow\ s\ {\rm allowed}}}
           (3/2)^{\Omega(d)}\ind_{d\mid Y_i(u)}\ind_{(d,u)=1},
\end{equation}
where \(s\) in the restriction runs over primes.
A number with many prime factors has a small divisor with many
prime factors, obtained by keeping the smallest ones. The weight
makes that divisor expensive. The base \(3/2\) also leaves a
convergent geometric series at the smallest prime, two.

\begin{lemma}\label{lem:weighted}
In the law conditioned on the class and on \(\mathcal S\),
\[
 \E W_i(u)\ll_{a,b,r,\eps}
 \begin{cases}
   (J(i+1))^{C_3}&\text{shorter range},\ i\le K,\\
   T^{C_3}&\text{shorter range},\ i>K,\\
   Z^{2c_0}T^{C_3}&\text{fewer exceptions},
 \end{cases}
\]
where \(C_3\) and the implied constant are independent of \(J\).
\end{lemma}

\begin{proof}
Start with the law conditioned only on the class. For each \(d\),
in bounding the summand times \(\ind_{\mathcal S}\), drop the sieve
primes dividing \(d\) and use the upper polynomial in~\eqref{eq:bon}.
The new model probability is at most \(2^{\omega(d)}V\).
Expand the root test on units modulo \(d\). At a prime power
\(s^e\) the map \(x\mapsto x^D\) on units has kernel of size at
most \(2D\), by the structure of the unit group, including at two.
Thus every coefficient of the root test is bounded by
\((2D)^{\omega(d)}/\varphi(d)\). The indicator \(\ind_{(d,u)=1}\)
makes the expansion valid on nonunits as well, with characters
extended by zero.

The remaining sieve uses primes coprime to \(d\). Its expansion is
on units at primes where every draw is a unit. A character of
conductor \(f_2\) there can therefore be evaluated at \(u\) using
just that conductor. Combining with a character of conductor
\(f_1\mid d\) in the root test gives an induced character modulo
\(df_2\) of conductor \(f=f_1 f_2\). Since
\(f_2\le Z^{1/12}\) in the shorter range and
\(f_2\le Z^{T^{15}}\) for fewer exceptions, we always have
\(df_2\le F_{\max}\). For fixed \(d\) a given primitive
character has at most one such decomposition. The conditional
expectation of this lift costs at most \(B_\chi\).

To see exactly how the sum over \(d\) behaves, fix the primitive
character of conductor \(f\). Divide by the lower bound \(V/2\)
in~\eqref{eq:survival}. By~\eqref{eq:relative}, including the constant
coefficient when \(f_2=1\), the remaining absolute coefficient for
this \(d\), including the weight, is at most a constant times
\begin{equation}\label{eq:coefficient}
          \frac{(4D)^{\omega(d)}(3/2)^{\Omega(d)}}{\varphi(d)}
                             f_2^{-1/2}.
\end{equation}
Each prime power \(s^a\Vert f\) comes from the root test or
from the sieve. The two sources are disjoint because we dropped
the sieve primes dividing \(d\).
If \(s\mid d\), then \(s^a\mid d\) and summing over exponents
\(e\ge a\) costs
\[
           \sum_{e\ge a}\frac{4D(3/2)^e}{\varphi(s^e)}
                            \ll_D (3/(2s))^a .
\]
If \(s\nmid d\), it must come from the sieve, at cost \(s^{-1/2}\)
and only for \(a=1\). Together these local factors multiply to
\(O_D(f^{-1/4})\). For all sufficiently large primes the factor is
at most \(s^{-a/4}\), and at the finitely many smaller ones use
\(3/(2s)<s^{-1/4}\) to absorb the constants once per prime.

Outside \(f\) the Euler product is bounded by
\[
             \exp\left(O_D\left(
              \sum_{\substack{s\le Z^{N/16}\\s\ {\rm allowed}}}
                                      1/s\right)\right).
\]
For the first line of the lemma the reciprocal sum is
\(O(1+\log\log P_i+\log(N(i+1)^4/\gamma))\).
Here \(N=J^{22}\) and \(\gamma^{-1}=O_D(J^2)\), so exponentiating
costs only a fixed power of \(J(i+1)\). For the remaining lines
the sum is \(O(\log T)\) since \(N\le T^{121}\) for sufficiently
large \(Z\) in either case. Summing \(f^{-1/4}B_\chi\) by
Lemma~\ref{lem:means} proves the bounds.
\end{proof}

\subsection{From the weighted estimate to all the tails}

Consider the part of \(Y_i(u)\) coprime to \(u\). No prime of
\(Q\) divides it by Section~\ref{sec:prescribe}. If it has more
than \(i/8\) prime factors with multiplicity, the smallest
\(l=\lfloor i/(500 A_0)\rfloor\) have product at most
\[
                  (Z^{A_0N})^{8l/i}\le Z^{N/16}
\]
by~\eqref{eq:size} and the geometric mean bound. They contribute
at least \((3/2)^l\) in~\eqref{eq:weight}. For some constant
\(\xi>0\) depending only on \(A_0\), Markov's inequality and
Lemma~\ref{lem:weighted} bound the probability of any violation
in the shorter range by a constant times
\[
       J^2\sum_{i>J}(J(i+1))^{C_3}e^{-\xi i}
          +J^2 T^{C_3}e^{-\xi K}.
\]
The first term can be made arbitrarily small by fixing \(J\)
large. The second tends to zero with \(Z\) at that fixed \(J\). For fewer exceptions the corresponding bound is
\(O(J^2 Z^{2c_0}T^{C_3}e^{-\xi J})=o(1)\) since \(J\ge T^4\).

Combining with~\eqref{eq:slot}, on a set of conditional probability
at least \(3/4\) the full tail arguments through \(H\) have divisor
counts at most
\[
                         \tau(t)\,2^{i/8}\ll_a 2^{i/8}.
\]
Indeed the content divides \(t\), and there are no factors from
\(u\) to restore. Since \(|F_a(y)|\le\|a\|_\infty\tau(y)\), the
absolute tail of each reading from position \(I+1\) through \(H\)
is \(O_a(q b^{-7I/8})\), with \(I=J\) or \(4J\). Beyond \(H\)
use the bound \(Z^{A_0N}+i\) on the argument, which gives
\(o(b^{-4J})\) for the weighted sum by the choice of \(H\).
This gives property (c) of Section~\ref{sec:requirements}.

\section{Matching the errors and completing the proof}\label{sec:finish}

It remains to get property (a) on the same set of choices.
Consider \(e\in\mathcal E\) and write \(e_*=e/(e,t)\).
All primes from the list avoid \(e\). In each short argument
\(A u^D+B'\), the leading coefficient is \(t\) times a unit
modulo \(e\).

\subsection{Small errors}

Suppose \(e_*\le Z^\beta\). If every prime of \(e_*\) belongs to
\(\mathcal B_0\), then \(e\mid M\) by~\eqref{eq:M}, and the two
arguments agree modulo \(e\). Otherwise take a prime \(s\mid e_*\)
outside \(\mathcal B_0\). In the shorter range
\[
                 P_{4J}<s\le Z^\beta\le z_{4J},\qquad s\nmid t,
\]
by~\eqref{eq:beta} and the separation of prime factors of \(t\).
In the other case \(T^{100}<s\le Z^{1/2}\) and \(s\nmid t\) by
construction. Hence \(s\nmid A\) and the sieve excludes divisibility
by \(s\) at both signs. In either case~\eqref{eq:agree} applies.

\subsection{Larger errors}

Suppose \(e_*>Z^\beta\). Divisibility by \(e\) is impossible unless
\((e,t)\mid B'\), and then it requires \(u^D\) to be in a prescribed
class modulo \(e_*\). Suppose first there is a divisor
\[
                       d\mid e_*,\qquad Z^\beta<d\le Z^{N/10}.
\]
All draws are units modulo \(d\). In the shorter range
\eqref{eq:mshort} and character inversion give probability
\[
            \ll_{N,\eps}\frac{(2D)^{\omega(d)}T^N}{\varphi(d)}
                   \le Z^{-\beta+o(1)}
\]
before conditioning on survival. We used \(\varphi(d)\ge d/2^{\omega(d)}\)
and \(C^{\omega(d)}=d^{o(1)}\) for fixed \(C\), by the factorial
bound for a product of distinct primes. Even division by \(V/2\)
is harmless by~\eqref{eq:level}.

For fewer exceptions \(V\) can be much smaller. As in the proof of
Lemma~\ref{lem:weighted}, drop the sieve primes dividing \(d\)
and expand the upper polynomial with the root condition.
Now \(df_2\le Z^{N/10+T^{15}}\le F_{\max}\).
After dividing by \(V/2\), we obtain
\begin{equation}\label{eq:large}
       \Prob\big(\{e\mid A u^D+B'\}\mid u\equiv u_0\bmod Q,\ \mathcal S\big)
       \ll \frac{(4D)^{\omega(d)}}{\varphi(d)}
                \sum_{h\ge0}2^{-h/2} S(2^{h+1}d).
\end{equation}
Indeed group the remaining sieve conductors by \(2^h\le f_2<2^{h+1}\).
The full conductor \(f_1 f_2\) is at most \(2^{h+1}d\) and again
each primitive character occurs at most once for this \(d\).
By~\eqref{eq:mlong} the sum is \(O(Z^{2c_0}+d^{20c_0})\),
since \(20c_0<1/2\).
Since \(d>Z^{1/2}\), the probability is at most \(d^{-1+20c_0+o(1)}
\le Z^{-1/3}\).

Finally, if there is no divisor in the displayed range, multiply
the prime factors of \(e_*\), with multiplicity, until the product
first exceeds \(Z^\beta\). The last prime \(p\) must exceed
\(Z^{N/10-\beta}>Z^{N/20}\). Before either conditioning, fix all but
\(l=\lfloor N/40\rfloor\) draws. The remaining product is less than
\(p\), so the congruence modulo \(p\) permits at most \(D\) integer
values for it. Each has probability at most \(l!/|\pr'|^l\).
By~\eqref{eq:uniform} and~\eqref{eq:survival}, imposing the two
conditions costs at most \(4 Z^B/V\). This leaves probability at
most \(Z^{-1}\) in either range. Indeed \(B=o(N)\) as \(J\) grows,
\(\log(l!)=o(lT)\) as \(Z\) grows, and \(\log(1/V)=o(NT)\).

There are \(O(J^3)\) short arguments and at most \(Z^\sigma\) errors.
In the shorter range their total failure probability is
\(O(J^3 Z^{\delta-\beta+o(1)})=o(1)\), and for fewer exceptions it
is \(O(J^3 Z^{c-1/3})=o(1)\). So we can meet property (a) along
with (b) and (c). The contradiction in Section~\ref{sec:requirements}
proves Theorem~\ref{th:quant}.

In the shorter range it was essential that the constant in the
weighted bound~\eqref{eq:mshort} be independent of the lengths of
the products. It let us fix \(C_2\) and then \(J\) before taking
\(Z\) large. Thus both the exponent of \(Y\) and the positive
\(\delta\) in~\eqref{eq:poly} are fixed. The estimates impose no
contradiction for a general infinite selection with many changes
at every prime. Erd\H{o}s's question for arbitrary selections remains
open in this work.

\section{Verification}\label{sec:checks}

Run \texttt{python3 checks/check.py} from the extracted archive
with Python 3.9 or later. The program uses exact arithmetic.
It checks the power classes through \(4096\) for \(1\le r\le5\) and
\(8192\) coefficients each for squares and sums of two squares.
It tests Corollary~\ref{cor:both} on \(5451\) pairs of binary patterns
and checks \(368\,640\) coefficients after changing membership
at odd parts \(1,3\) in Corollary~\ref{cor:deletions}.

The remaining checks cover record prime powers, paired readings,
interpolation with shared factors, Fourier coefficients after
deletions and conditioning with one draw fixed. For \(b=r=2\),
\(m=1\), \(J=3\), \(H=14\) the program combines congruences at
\(377\) primes and tests all \(31\,668\) prime-position pairs.
The archive's \texttt{checks/README.md} describes these finite
tests. The asymptotic estimates rest on the proofs above.

\clearpage
\noindent\textbf{Independent review.}
On 16 December 2026 separate AI reviews of the mathematics and
exposition of the 22- and 24-page drafts found no proof gaps.
The second review covered Corollary~\ref{cor:deletions}, reproduced
all eleven finite checks and supplied the example of deleting
powers of three, added after that review.

\end{document}